%% file: manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact identification and weak-nonlinearity limits of a thermal network coordinate},pdfauthor={Mark Gladden},pdfsubject={C173 / MX010-05 research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\homc}{hom}
\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\spanof}{span}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}

\newcommand{\dd}{\,\mathrm d}
\title{Exact identification and weak-nonlinearity limits\\of a thermal network coordinate}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study what a single passive coordinate can reveal about a finite interacting thermal system. For an equilibrium diffusion with positive centered onsite quartic potentials, isotropic noise and calibrated unweighted readout, the complete stationary sum-process law on any positive interval identifies the dimension, temperature, total quadratic matrix, quartic strengths and fields up to a common permutation. The proof combines observation-word identities with a parameter-free quadratic extractor and a joint invariant certificate. Exact identification nevertheless coexists with severe statistical degeneracy near the harmonic limit. In a regular-graph spring subclass, bounded-treewidth homomorphism agreement delays the first distinguishing path-law coefficients. For the Rook and Shrikhande graphs, fixed-window squared Hellinger distance is of order the eighth power of the onsite quartic strength. We prove a positive local profile after singular calibration directions are included and quantify a temporal-memory contribution in a derivative-first harmonic calculation. These results distinguish complete-law identification from finite-record information. A duration-uniform nonlinear eighth-order bound, and hence matching necessity for one long record, remain open.
\end{abstract}
\vspace{0.5em}
\begin{center}\footnotesize Analytic proofs, exact computational certificates, and conditional formal verification are distinguished in Section~\ref{sec:verification}.\end{center}
\vspace{0.5em}]

\section{Introduction}\label{sec:intro}
A single collective displacement can conceal an interaction network in the harmonic regime. If every site has the same linear restoring force and the interactions are springs, summing the equations removes the spring forces. The observed sum is then an Ornstein--Uhlenbeck process whose law does not depend on the graph. Positive onsite quartic forces change this conclusion: independent thermal fluctuations are mixed into the aggregate by the nonlinearity. We prove that the complete law can determine all physical parameters in a specified finite model, while its distinguishing statistical information can vanish to high order as the quartic forces weaken.

Three experiments must be separated. A \emph{complete law} supplies all finite-dimensional distributions exactly. Repeated \emph{independent equilibrium windows} supply independent samples of one fixed-duration path law. A \emph{single long record} supplies a dependent path whose duration grows. An identification theorem for the first experiment gives neither a recovery algorithm nor a sample-size guarantee for the others. Our principal quantitative obstruction concerns the second experiment. For the Rook/Shrikhande pair in the third experiment, a sufficient observation-duration condition is available, but its matching necessity remains unproved.

\subsection{Relation to earlier work}
Picci~\cite{Picci1977} relates identifiability to sufficient statistics and discusses applications to linear dynamical systems. Algebraic observation functionals also have a substantial history in stochastic identification. Krishnaprasad, Marcus and Hazewinkel~\cite{KMH1983} treat unknown parameters in linear hidden systems by adjoining constant parameter states and using current algebras in a nonlinear filtering problem. Hazewinkel~\cite{Hazewinkel1988} explicitly discusses the similarity ambiguity of linear realizations. Potential derivatives obtained from commutators and Euler operators occur in estimation-algebra classification~\cite{JiaoYau2023,WuYau2006,ShiYau2017}. We use these established operations to construct a parameter-free quadratic extractor and a simultaneous orbit-separation argument for a centered quartic physical family, including unknown dimension and repeated quartic strengths. Modern stochastic realization theory also studies Lie/Hankel rank and functional It\^o expansions~\cite{VeeravalliRaginsky2025}; existence or dimension of a causal realization is distinct from uniqueness of physical parameters given a passive output law.

Network reconstruction results often concern different information. Shandilya and Timme~\cite{ShandilyaTimme2011} observe node-resolved trajectories, while Bento, Ibrahimi and Montanari~\cite{BentoEtAl2010} give sparse-SDE learning guarantees from full-vector observations. Continuous Lyapunov models use the full stationary covariance and specified drift structure~\cite{DettlingEtAl2023}. For known isotropic noise and symmetric positive drift, that covariance directly gives $\Sigma=TK^{-1}$. Huang, Yau and Yueh~\cite[Section 2, Remark 2.1]{HuangYauYueh2015} similarly recover a graph from the full vertex-indexed two-point Green-function matrix of a free scalar field at a known positive mass parameter. Those results retain vertex-pair information; the harmonic obstruction here arises because only the sum is observed. Nonlinearity distinguishing linearly isospectral systems is also established physical intuition~\cite{ChaunsaliEtAl2017}; the present result concerns an unforced equilibrium law and a quantitative path-space degeneracy.

The statistical mechanism has equally important precedents. Bounded-treewidth homomorphism counts are related to Weisfeiler--Leman equivalence~\cite{DellGroheRattan2018}, and regular hard pairs are known~\cite{FuhlbruckEtAl2020}. Invariant degree controls sample complexity in Gaussian orbit-recovery experiments~\cite{BandeiraEtAl2023}. Higher-order scores and nuisance projections are standard responses to singular information matrices~\cite{DovononAtchade2020}, with related local-conic and mixed-identification theories~\cite{DacunhaCastelleGassiat1997,DovononEtAl2023}. The contribution below is the model-specific bridge from graph contractions to scalar diffusion likelihoods, the forced calibration scales, and their fixed-window profile. The comparisons above locate the contribution within these established methods.

\section{Models and observation experiments}\label{sec:model}
The broad model has unknown $N\in\{1,2,\ldots\}$, $T>0$, $g_i>0$, $h\in\R^N$, and real symmetric $K$. With calibrated time and mobility one,
\begin{align}
\dd X_i&=-\bigl[(KX)_i+g_iX_i^3+h_i\bigr]\dd t+\sqrt{2T}\dd W_i,\label{eq:broad}\\
V(x)&=\tfrac12x^{\mathrm T}Kx+\tfrac14\sum_i g_i x_i^4+h^{\mathrm T}x.\label{eq:potential}
\end{align}
The Brownian coordinates are independent. Initialization is the Gibbs law $\mu(\dd x)=Z_V^{-1}e^{-V(x)/T}\dd x$, and the calibrated observation is
\begin{equation}Y_t=\one^{\mathrm T}X_t.\label{eq:observation}\end{equation}
The positive quartic leading form makes $V(x)\ge c|x|^4-C$, even for indefinite $K$. The diffusion is nonexplosive, reversible, and has a smooth strictly positive invariant density. The quartic centers are fixed: there are no cubic terms in $V$. The parameter $K$ is the \emph{total} quadratic matrix, not a separately identified decomposition into trap and interactions.

For the statistical results we restrict the model. Let $G$ be a finite simple $d$-regular graph on $N$ vertices, with adjacency matrix $A_G$ and Laplacian $L_G=dI-A_G$. Fix positive $\alpha,\kappa,T$ and put
\begin{equation}
K_G=\alpha I+\kappa L_G,\qquad g_i=g\ge0,\qquad h=0.\label{eq:graphmodel}
\end{equation}
Here $g$ is the \emph{onsite quartic strength}. The spring coupling is $\kappa$, which remains positive as $g\downarrow0$. We call this the weak-nonlinearity limit, not the small-spring limit. Write $P_{G,g}^{\tau}$ for the stationary scalar path law on $[0,\tau]$. At $g=0$ its graph-independent reference is
\begin{equation}
\dd Y=-\alpha Y\dd t+\sigma\dd B,\quad \sigma^2=2NT,\quad Y_0\sim N(0,NT/\alpha).\label{eq:ou}
\end{equation}
We denote this law by $Q_\alpha^\tau$, or $Q$ when parameters and horizon are fixed.

Our Hellinger convention is
\begin{equation}
h^2(P,P')=\int(\sqrt p-\sqrt {p'})^2\dd\nu,\label{eq:hellinger}
\end{equation}
with no factor $1/2$. All jets are finite right Taylor coefficients at $g=0$. Thus $q_4$ below is a coefficient of $g^4$, not a raw fourth derivative. Constants in fixed-window statements may depend on the graph pair, parameters and $\tau$.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.21\textwidth}p{0.27\textwidth}p{0.17\textwidth}X@{}}
\toprule
Information supplied & Model and calibration & Limit & Conclusion \\\midrule
Complete continuous scalar law & Model \eqref{eq:broad}; unknown $N,T,K,g,h$ & Any positive fixed interval & One common permutation is the only ambiguity.\\
Complete sampled sequence law & Same model; known cadence; optionally unknown iid Gaussian readout variance & Entire sequence law & Exact identification, without a stability claim.\\
Independent equilibrium windows & Fixed regular-graph pair; known $\alpha,\kappa,T,g$ & Fixed $\tau$, $g\downarrow0$ & Rook/Shrikhande threshold $ng^8$.\\
Locally profiled windows & Alternative $\alpha,\kappa,g$ in a small fixed box; $T$ known & Fixed $\tau$, $g\downarrow0$ & Positive profiled $g^8$ coefficient.\\
Harmonic coefficient & Unit $\alpha,\kappa,T$; fixed spring & Differentiate first, then $\tau\to\infty$ & Exact memory/current coefficient comparison.\\
One nonlinear long record & Calibrated Rook/Shrikhande pair; known $\alpha,\kappa,T,g$ & $g\downarrow0$, $t\to\infty$ & $tg^8\to\infty$ sufficient; matching necessity open.\\
\bottomrule
\end{tabularx}
\caption{The observation experiments have different quantifiers. In particular, neither exact-law identification nor a derivative-first coefficient supplies a nonlinear long-record lower bound.}\label{tab:experiments}
\end{table*}

\section{Exact identification from the scalar law}\label{sec:identification}
\begin{theorem}[Complete-law identification]\label{thm:identification}
Within \eqref{eq:broad}--\eqref{eq:observation}, equality of the stationary scalar process laws on any interval of positive length implies equality of $N,T$ and equality of $(K,g,h)$ up to one common coordinate permutation. Conversely, such a permutation preserves the scalar law. No definiteness or simple-spectrum hypothesis on $K$, and no distinctness hypothesis on the $g_i$, is required.
\end{theorem}
The proof has four stages: access to finite operator words, a parameter-free quadratic extractor, recovery of quartic groups, and a joint interaction/field certificate. These are expectation identities, not reconstruction of hidden trajectories.

\subsection{Observable word expectations}
Put $H=-\cL=-T\Delta+\nabla V\cdot\nabla$, $M=M_{\sum_i x_i}$, and $[F,G]=FG-GF$. With $M_f$ denoting multiplication by $f$, the scalar law determines
\begin{equation}
\begin{split}
&\left.\partial_{t_1}^{r_1}\cdots\partial_{t_m}^{r_m}\E\prod_{j=0}^m Y_{t_1+\cdots+t_j}^{a_j}\right|_{\mathbf t=0+}\\
&\quad=(-1)^{\sum r_j}\ip{1}{M^{a_0}H^{r_1}M^{a_1}\cdots H^{r_m}M^{a_m}1}_{\mu}.
\end{split}\label{eq:words}
\end{equation}
The derivatives are taken from the rightmost gap to the leftmost. Every polynomial belongs to every finite iterated generator domain in every finite $L^q(\mu)$: approximate by smooth radial cutoffs and use the quartic tail to dominate all escaping-annulus errors. Multiplication by a polynomial maps $L^{2q}$ to $L^q$ by H\"older. Taking sufficiently large finite exponents at the start proves \eqref{eq:words} without asserting boundedness of $M$, joint analyticity, or convergence of an infinite series.

\subsection{A universal quadratic extractor}
Set $D=\sum_i\partial_i$, $A=[H,M]$, and $B=[H,A]$. The ground-state transform gives, for calculation only,
\begin{equation}
H_s=-T\Delta+U,\quad U=\frac{|Kx+gx^3+h|^2}{4T}-\frac{\tr K+3\sum_i g_ix_i^2}{2}.\label{eq:ground}
\end{equation}
Multipliers are unchanged and $A$ becomes $-2TD$. Writing $r=K\one$, direct differentiation gives
\begin{align}
B&=M_b,\notag\\
b&=(Kx+gx^3+h)\cdot(r+3gx^2)-6T\sum_i g_ix_i,\notag\\
D^3b&=180\sum_i g_i^2x_i^2+24\sum_i g_ir_i.\label{eq:third}
\end{align}
Consequently the word
\begin{equation}
E=-\frac{\ad_A^3B}{1440}=M_{q+c},\quad q=\sum_i a_ix_i^2,\quad a_i=T^3g_i^2>0,\label{eq:extractor}
\end{equation}
where $c=(2T^3/15)\sum_i g_ir_i$, requires no known parameter. The interaction terms in $b$ contribute only the constant in \eqref{eq:third}; field terms disappear. Appendix~\ref{app:operators} gives the remaining extraction identities.

The moments of $E$ are word expectations. Since $E$ is quadratic, the Gibbs tail gives $\E e^{\eta E^2}<\infty$ for some $\eta>0$, so these moments determine its law. This moment-determinacy assertion is needed only for this particular quadratic pushforward. Its lower support endpoint is $c$. If $A_0=\operatorname{diag}(a_i)$ and $\rho$ is the Gibbs density, a change of variables gives
\begin{equation}
\Pr(E-c\le\epsilon)\sim\frac{\rho(0)\operatorname{vol}(B_N)}{\sqrt{\det A_0}}\epsilon^{N/2}.\label{eq:smallball}
\end{equation}
Thus the scalar law determines
\begin{equation}
N=2\lim_{\epsilon\downarrow0}\frac{\log\Pr(E-c\le\epsilon)}{\log\epsilon},\qquad
T=\frac{[Y]_t}{2Nt}.\label{eq:calibration}
\end{equation}
Dimension is identified \emph{before} temperature-dependent normalization is used. Small-ball inversion is an ideal-law operation; it is not a proposed finite-data procedure.

\subsection{Quartic groups and Euler grading}
The carr\'e-du-champ identity
\begin{equation}
[[H,M_f],M_\ell]=-2TM_{\nabla f\cdot\nabla\ell}\label{eq:carre}
\end{equation}
manufactures $G_k=M_{\sum_i a_i^kx_i}$ recursively from $G_0=M$ by $G_{k+1}=-(4T)^{-1}[[H,E],G_k]$. Hence
\begin{equation}
-\frac1{2T}[[H,G_0],G_k]=\left(\sum_i a_i^k\right)I.\label{eq:powers}
\end{equation}
Newton identities recover the multiset of positive $a_i$, and then $g_i=\sqrt{a_i/T^3}$.

Let $\lambda_1,\ldots,\lambda_m$ be the distinct $a_i$. Repeated use of \eqref{eq:carre} produces $\sum_i a_i^kx_i^2$. Interpolation on the nonzero $\lambda_\ell$ produces the group quadratics $K_{2,\ell}=M_{\sum_{a_i=\lambda_\ell}x_i^2}$ and their sum $K_2$. If $J=[H,K_2]$, then in the ground-state representation
\begin{equation}
J=-4T\sum_i x_i\partial_i-2TN,\qquad [J,M_f]=-4TM_{\mathcal Ef}.\label{eq:euler}
\end{equation}
Here $\mathcal E$ is the Euler operator. Groupwise versions and a cubic extractor give every group power sum $\sum_{a_i=\lambda_\ell}x_i^k$. Their products generate the invariant ring of $\cG=\prod_\ell\mathfrak S_{n_\ell}$. No artificial site labels are obtained when strengths coincide; the group is retained.

Euler grading and potential differentiation have precedents in estimation algebras~\cite{JiaoYau2023,WuYau2006,ShiYau2017}. Their role here is to isolate, by finite polynomials in $\ad_J$, the multipliers
\begin{equation}
P_4(x)=\sum_i g_ix_i^3(Kx)_i,\qquad P_3(x)=\sum_i g_ih_ix_i^3.\label{eq:signatures}
\end{equation}
The degree projectors in Appendix~\ref{app:operators} are finite words in the original $H,M$; the ground-state transform introduces no new observation.

\subsection{One permutation for both signatures}
After initially aligning the recovered $g$ vectors, fix one source pair $\theta=(K,h)$ and form
\begin{equation}
\begin{split}
\Psi_\theta(x,z_4,z_3)=\prod_{\sigma\in\cG}\bigl\{&[z_4-P_{4,\theta}(P_\sigma x)]^2\\
&+[z_3-P_{3,\theta}(P_\sigma x)]^2\bigr\}.
\end{split}\label{eq:orbit}
\end{equation}
Its coefficients in $z_4,z_3$ are $\cG$-invariant, hence accessible from the group power sums. Substituting the accessible multipliers $P_4,P_3$ makes the squared expectation of \eqref{eq:orbit} a finite-word statistic. It vanishes in the source model and therefore in any target model with the same scalar law. Strict positivity of the target Gibbs density promotes this to a polynomial identity.

The real polynomial ring is an integral domain, so one factor of the product vanishes identically. A sum of two real polynomial squares vanishes only if both do. Thus \emph{the same} $\sigma$ aligns $P_4$ and $P_3$. Their coefficients $g_iK_{ij}$ and $g_ih_i$ recover $K,h$ jointly. This proves Theorem~\ref{thm:identification}. Separate orbit certificates for $P_4$ and $P_3$ would not suffice.

\subsection{Boundaries of the theorem}
Every positive quartic matters. An isolated harmonic two-site block with $K=\alpha I+L_w$ has a sum law independent of its internal spring $w$; appending it to an anharmonic system defeats a theorem allowing arbitrary zero $g_i$. Unknown sensor gain also creates a gauge: $X'=sX$ gives $T'=s^2T$, $g_i'=g_i/s^2$, $h'=sh$, and $K'=K$. Unknown mobility confounds time and energy scales. Allowing arbitrary quartic centers introduces sum-preserving hidden translations. Nonsymmetric interactions, correlated baths, nonlinear pair potentials, underdamped dynamics and nonequilibrium initialization are not covered. The orbit product can be factorial in group size, and calibration uses an entire determined distribution. No uniform finite-order or efficient reconstruction guarantee is asserted.

\section{Exact sampling and Gaussian readout noise}\label{sec:sampling}
\begin{proposition}[Reversible sampling]\label{prop:sampling}
For a stationary hidden process with a strongly continuous self-adjoint Markov semigroup $P_t$, the entire sequence law of any scalar observation $f(X_{n\Delta})$, at known $\Delta>0$, determines all its continuous-time finite-dimensional laws.
\end{proposition}
\begin{proof}
The spectrum of $P_\Delta$ lies in $[0,1]$, and $P_t=(P_\Delta)^{t/\Delta}$. Uniform polynomial approximation of $x^{t/\Delta}$ on $[0,1]$ gives operator-norm approximation by polynomials in $P_\Delta$. For bounded observation multipliers $M_{b_j}$, expand each factor in
$\ip{1}{M_{b_0}P_{t_1}M_{b_1}\cdots P_{t_m}M_{b_m}1}$.
Every term is a sequence-law correlation with nonnegative integer gaps; zero gaps combine adjacent multipliers. Norm convergence gives the continuous-time correlation. Bounded characteristic-function multipliers determine all finite-dimensional laws.
\end{proof}
The observed process need not itself be Markov. Continuous sample paths then determine its path law, so Theorem~\ref{thm:identification} applies to the complete sampled sequence law. Reversible spectral reasoning has established antecedents~\cite{ChenEtAl2009}; this proof specifies its use with a partial output. The infinite-law quantifier is essential. It does not identify a finite sufficient block or provide stable interpolation. Without reversibility, noisy circle rotations with drifts $\omega$ and $\omega+2\pi/\Delta$ have identical sampled skeletons but different subgrid correlations.

\begin{corollary}[Unknown independent Gaussian variance]\label{cor:noise}
If $Z_n=Y_{n\Delta}+\epsilon_n$, with iid centered Gaussian $\epsilon_n$ independent of the full physical process and of unknown finite variance $s^2$, the complete sequence law of $Z$ identifies $s^2$ and the parameters of Theorem~\ref{thm:identification}.
\end{corollary}
\begin{proof}
The quartic Gibbs tail and Young's inequality give $\log\E e^{tY_0}=O(1+|t|^{4/3})$ above; Jensen gives a linear lower bound. Therefore
\begin{equation}s^2=\lim_{t\to+\infty}\frac{2}{t^2}\log\E e^{tZ_0}.\label{eq:noise}\end{equation}
The known Gaussian factor $e^{-s^2\sum_j u_j^2/2}$ never vanishes, so division of every block characteristic function recovers the clean sequence law. Apply Proposition~\ref{prop:sampling}.
\end{proof}
Unknown-noise identifiability is not new in general; translation hidden Markov models provide a substantial comparison~\cite{GassiatEtAl2020}. Their hidden-Markov hypotheses do not automatically hold for this aggregate. Our elementary Gaussian argument covers neither colored nor state-dependent noise, and offers no stable tail estimation or deconvolution rate.

\section{Weak nonlinearity and graph cancellations}\label{sec:weak}
We now use only the regular-graph model \eqref{eq:graphmodel}. The positive spring assumption enables a particularly useful full-likelihood bound.

\subsection{The full likelihood and the observation map}
Let $Q_G$ be the stationary full-state harmonic law, with $S_j(x)=\sum_i x_i^j$. Girsanov's formula including the Gibbs initial ratio gives
\begin{align}
R_{G,t}(g)&=c_G(g)\exp[-ga_t-g^2b_t],\label{eq:likelihood}\\
a_t&=\frac{S_4(X_0)+S_4(X_t)}{8T}+\frac1{2T}\int_0^t\sum_iX_i^3(K_GX)_i\dd s\notag\\
&\hspace{5em}-\frac32\int_0^t S_2(X_s)\dd s,\label{eq:a}\\
b_t&=\frac1{4T}\int_0^t S_6(X_s)\dd s,\notag\\
c_G(g)&=\left[\E_{\mu_{G,0}}e^{-gS_4/(4T)}\right]^{-1}.\label{eq:b}
\end{align}
In particular $R_{G,0}$ is not one. Since
\begin{equation}
\begin{split}
\sum_i x_i^3(K_Gx)_i&=\alpha S_4\\
&\quad+\kappa\sum_{\{i,j\}\in E(G)}(x_i^3-x_j^3)(x_i-x_j)\\
&\ge\alpha S_4,
\end{split}
\label{eq:springpositive}
\end{equation}
completing the square in $\alpha x^4/(2T)-3x^2/2$ gives
\begin{equation}
\begin{gathered}
a_t\ge-\frac{9NTt}{8\alpha},\\
0<R_{G,t}(g)\le c_G(g_0)e^{9NT\tau g_0/(8\alpha)}\quad(t\le\tau).
\end{gathered}\label{eq:bound}
\end{equation}
The same bound holds for consistently stopped endpoints and integrals, making the localized densities uniformly integrable. This proves that \eqref{eq:likelihood} is the actual likelihood. It avoids an invalid Novikov argument using an exponential Gaussian sixth moment.

Conditioning with a \emph{fixed harmonic} conditional kernel gives $r_G(g)=\E_{Q_G}[R_G(g)\mid Y]$, the observed density relative to $Q$. Polynomial derivative envelopes and a conditional-score argument show that $g\mapsto\sqrt{r_G(g)}$ is right $C^k$ into $L^2(Q)$ for every fixed finite $k$. Appendix~\ref{app:regularity} proves the strong continuity and differentiation steps. First-order DQM under coarsening is classical~\cite{Pollard2012}; it alone would not supply this high-order result.

\subsection{Why graph homomorphisms enter}
Under $Q_G$, $X_t=(Y_t/N)\one+Z_t$, and the full Gaussian processes $Y,Z$ are independent. A transformed leg $K_G^aX$, $a\in\{0,1\}$, has conditional mean $\alpha^aY/N$ and dark covariance
\begin{equation}
TK_G^{a+b-1}e^{-K_G|s-t|}-\frac{T\alpha^{a+b-1}}N e^{-\alpha|s-t|}\one\one^{\mathrm T}.\label{eq:darkcov}
\end{equation}
Thus $X_i^3(K_GX)_i$ has one spatial center $i$, not two: the apparent index inside $K_GX$ is absorbed by the transformed covariance.

At density order $j$, a term $a^rb^s$ has $r+2s=j$ and at most $r+s\le j$ centers. On the union of the two fixed graphs' adjacency spectra, a single finite interpolation polynomial represents each kernel in \eqref{eq:darkcov} exactly, with a separate all-ones term. Replacing $A^\ell$ by a length-$\ell$ walk converts Wick contractions into graph homomorphism counts. The identity matrix identifies original centers; an all-ones factor removes a restriction. A central bag of the remaining $v\le j$ centers, with bags of size at most three along each attached walk, gives
\begin{equation}\tw(F)\le\max(v-1,2).\label{eq:treewidth}\end{equation}
The width-two floor accounts for cycles made by subdivided loops or parallel paths. Appendix~\ref{app:treewidth} details the decomposition.

\begin{theorem}[Fixed-window hierarchy]\label{thm:hierarchy}
Let $w$ be an integer with $w\ge2$. Fix two same-size, same-degree finite simple graphs $G,H$, positive $\alpha,\kappa,T$, and $\tau>0$. If $\homc(F,G)=\homc(F,H)$ for every simple graph $F$ of treewidth at most $w$, their observed density jets agree through order $w+1$, and
\begin{equation}h^2(P_{G,g}^\tau,P_{H,g}^\tau)=O(g^{2w+4})\qquad(g\downarrow0).\label{eq:hierarchy}\end{equation}
\end{theorem}
\begin{proof}
The center count and \eqref{eq:treewidth} make every contraction through order $w+1$ equal. The stationary normalizer has the same accounting. Integrating the conditional coefficients preserves equality. The square-root chain rule gives matching root-density jets, and the $L^2$ Taylor remainder of order $w+2$ gives \eqref{eq:hierarchy}.
\end{proof}
The homomorphism/WL equivalence belongs to Dell, Grohe and Rattan~\cite[Theorem 3]{DellGroheRattan2018}; we state the assumption directly to avoid changes of WL convention. Known regular pairs give arbitrarily high finite-order obstructions across increasing graph sizes~\cite[Theorem 4.1]{FuhlbruckEtAl2020}. Some permitted constructions are disconnected. One chooses the pair before taking $g\downarrow0$: this is neither one fixed pair agreeing to all orders nor a uniform joint $N,g$ limit.

\subsection{A sharp exponent for Rook and Shrikhande}
Let $R$ be the $4\times4$ Rook graph and $S$ the Shrikhande graph. Both have strongly regular parameters $(16,6,2,2)$ and adjacency spectrum $6,2,-2$ with multiplicities $1,6,9$. Their kernels lie in $\spanof\{I,A,J\}$, and all relation counts on at most three centers agree. Of the 64 labeled simple patterns on four centers, only $K_4$ has different homomorphism counts: $192$ for $R$ and $0$ for $S$. Thus the first possible density contrast is order four.

The stationary contrast is explicit. Put $q=\kappa/\alpha$, $\varepsilon=gT/\alpha^2$, and $Z=Y/\sqrt{16T/\alpha}$. For probabilists' Hermite polynomials,
\begin{align}
\frac{p_{R,g}-p_{S,g}}{p_0}&=\varepsilon^4 F_q(Z)+O_{L^2}(\varepsilon^5),\label{eq:static}\\
F_q&=a_2(q)H_2+a_4(q)H_4,\notag\\
f(q)&=\frac{q}{(1+4q)(1+8q)},\notag\\
a_2(q)&=\frac{1944f(q)^6q}{1+8q},\quad a_4(q)=\frac{81}{2}f(q)^6.\label{eq:staticcoeff}
\end{align}
Appendix~\ref{app:score} supplies a finite Gaussian coefficient formula that yields both the static and the complete path contrast. At unit parameters,
\begin{equation}
q_{4,0}=\frac8{307546875}H_2(Y/4)+\frac1{205031250}H_4(Y/4),\label{eq:staticunit}
\end{equation}
and
\begin{equation}
h^2(p_{R,g},p_{S,g})=\frac{91}{189170160644531250}g^8+o(g^8).\label{eq:statichell}
\end{equation}
Both Hermite components are required.

\begin{theorem}[Rook--Shrikhande path separation]\label{thm:rook}
For every fixed $\alpha,\kappa,T,\tau>0$,
\begin{equation}
h^2(P_{R,g}^\tau,P_{S,g}^\tau)=\frac14\norm{q_{4,\tau}}_{L^2(Q)}^2g^8+o(g^8)=\Theta(g^8).\label{eq:pathhell}
\end{equation}
Moreover $\E_Q[q_{4,\tau}\mid Y_0]=q_{4,0}$, where in general units $q_{4,0}=(T/\alpha^2)^4F_q(Z)$.
\end{theorem}
\begin{proof}
Lower jets agree. The strong root-density expansion gives the first equality. Density consistency, differentiated under the fixed-window envelopes, gives the conditional projection. Since $a_4(q)>0$, the static contrast is nonzero. Conditional contraction therefore gives $\norm{q_{4,\tau}}_2\ge\norm{q_{4,0}}_2>0$.
\end{proof}
For $n$ independent equilibrium windows, affinity tensorization and \eqref{eq:pathhell} give indistinguishability when $ng^8\to0$. Conversely, testing the average of $F_q$ at the initial observations, against the midpoint of its exact model expectations, is consistent when $ng^8\to\infty$: the mean difference is order $g^4$ and the variances remain bounded. This is a calibrated binary threshold, not an all-graph reconstruction bound. Common readout degradation preserves the lower bound but need not preserve the upper bound.

\begin{figure*}[t]
\centering\includegraphics[width=0.95\textwidth]{experiment_map.pdf}
\caption{The logical separation of experiments. The exact-law theorem holds at every positive onsite quartic strength in its model. The repeated-window threshold and single-record sufficiency concern the calibrated Rook/Shrikhande pair. The derivative-first harmonic coefficient does not supply the missing uniform nonlinear estimate for one growing record. The arrow denotes the fixed-window consequence for independent samples; the other panels do not assert implications between experiments.}\label{fig:map}
\end{figure*}

\section{Temporal information and singular calibration}\label{sec:profile}
A positive full-path coefficient need not survive calibration freedom. We first separate information in the current value from memory, then include a spring direction whose ordinary harmonic score is zero.

\subsection{The causal coefficient decomposition}
Density consistency makes $q_{4,t}$ a $Q$-martingale with nonzero initial value $q_{4,0}(Y_0)$. The finite endpoint/Volterra expression in Appendix~\ref{app:score} gives
\begin{equation}q_{4,t}=q_{4,0}(Y_0)+\int_0^t\xi_s\dd B_s.\label{eq:martingale}\end{equation}
Stationarity of the full nonlinear models, differentiated at zero, gives $\E[q_{4,t}f(Y_t)]=\E[q_{4,0}f(Y)]$. Differentiating in time and using self-adjointness of the harmonic OU generator yields
\begin{equation}
\E[\xi_t\mid Y_t]=\ell(Y_t),\qquad \ell(y)=\frac\sigma2q_{4,0}'(y).\label{eq:projection}
\end{equation}
The polynomial identity extends by Gaussian $L^2$ density. With $\eta_t=\xi_t-\ell(Y_t)$, It\^o isometry gives
\begin{equation}
\norm{q_{4,t}}_2^2=\norm{q_{4,0}}_2^2+tJ_{\rm current}+\int_0^t\E\eta_s^2\dd s,\quad J_{\rm current}=\E\ell(Y)^2.\label{eq:memory}
\end{equation}
This is a coefficient identity, not a finite-$g$ filtering formula. Memory as a source of hidden-network information is established in other settings~\cite{LacasaEtAl2018}; the concrete decomposition and coefficient are model specific.

For fixed $\kappa$, the $\alpha$ and $g$ harmonic scores have initial values
\begin{equation}
s_\alpha=-\frac{H_2}{2\alpha},\qquad
s_g=-\frac{3C_d}{2\alpha}H_2-\frac{T}{4N\alpha^2}H_4,\label{eq:regularscores}
\end{equation}
where $C_d=T(K^{-1})_{ii}$. Their stochastic integrands are $(\sigma/2)s_\alpha'$ and $(\sigma/2)s_g'$. The unique combination matching $q_{4,0}$ therefore also matches its entire current-value integrand. Its residual is $\int\eta\dd B$, orthogonal to both nuisance scores. A nonzero three-time kernel in $\xi$ proves strict memory for every $t>0$; Appendix~\ref{app:witness} explains the separating argument.

\subsection{Singular calibration of spring strength}
Let $L_n(a,k)$ denote the finite log-density coefficients in quartic parameter $u$, relative to the model's own harmonic law $Q_a$. All parameter derivatives below hold the \emph{physical} path $y$ fixed. Put
\begin{equation}
v(a,k)=\frac{T}{16}\left(\frac6{a+4k}+\frac9{a+8k}\right),\quad v_k=\partial_kv.\label{eq:v}
\end{equation}
At the baseline $(\alpha,\kappa)$, let $S_\alpha$ and $S_g=L_1$ be the full path scores. Direct Gaussian conditioning gives
\begin{equation}
\partial_kL_1=3v_kS_\alpha,\qquad
\mathcal K=\partial_kL_2-3v_k\partial_aL_1.\label{eq:singularscore}
\end{equation}
The ordinary $k$ score is zero at $u=0$, but its next confounded effect is not. Higher-order nuisance analysis is essential here, as anticipated by singular-score theory~\cite{DovononAtchade2020}. The inspected source for that comparison is the December 2015 author manuscript of the 2020 article.

The nonlocal two-time term of $L_2$ is
\begin{equation}
\frac9{4N^4}\int_0^\tau\!\int_0^\tau y_s^2y_t^2F(|s-t|)\dd s\dd t,\label{eq:twotime}
\end{equation}
where $F(r)=\sum_{\lambda}m_\lambda(\lambda+\alpha)^2\lambda^{-2}e^{-2\lambda r}$, with $(\lambda,m_\lambda)=(\alpha+4\kappa,6),(\alpha+8\kappa,9)$. Its spring derivative is strictly negative for every $r\ge0$. Two disjoint interior bump derivatives kill the one-time regular scores and detect $\mathcal K$. Consequently $\mathcal K\notin\spanof\{S_\alpha,S_g\}$.

After matching lower jets, the relevant paths are
\begin{equation}
 k=\kappa+Cg^2,\quad a=\alpha-3v_kCg^3+Ag^4,\quad u=g+Bg^4.\label{eq:gradedpath}
\end{equation}
Their fourth density contrast is $q_4-AS_\alpha-BS_g-C\mathcal K$. This grading is forced by the first three path jets; adding a zero spring-score column to a regular Fisher calculation misses it.

\begin{theorem}[Fixed-window local profile]\label{thm:profile}
Fix $\alpha,\kappa,T,\tau>0$ and $N=16$. There is a sufficiently small fixed compact box
\begin{equation}
\mathcal B=[\alpha-\epsilon_a,\alpha+\epsilon_a]\times[\kappa-\epsilon_k,\kappa+\epsilon_k]\times[0,\epsilon_u],\label{eq:box}
\end{equation}
inside the positive quadratic parameter region such that
\begin{equation}
\begin{split}
&\lim_{g\downarrow0}g^{-8}\inf_{(a,k,u)\in\mathcal B}h^2(P_{R,\alpha,\kappa,g}^\tau,P_{S,a,k,u}^\tau)\\
&\quad=\frac14\min_{A,B,C\in\R}\norm{q_4-AS_\alpha-BS_g-C\mathcal K}_2^2>0.
\end{split}\label{eq:profile}
\end{equation}
The infimum includes arbitrary nonsmooth or oscillatory parameter sequences in this box. Its radius may depend on the baseline and $\tau$.
\end{theorem}
Two ingredients beyond a formal path expansion are indispensable. First, joint $C^5$ root-density regularity gives a common local coordinate chart in the regular $a,u$ directions. Second, a uniformly nonzero reduced spring slope forces every competitive sequence to satisfy
\begin{equation}
\begin{gathered}
k-\kappa=O(g^2),\qquad u-g=O(g^4),\\
a-\alpha+3v_kg(k-\kappa)=O(g^4).
\end{gathered}\label{eq:localization}
\end{equation}
Only after this localization can a uniform fourth-order expansion be applied inside the infimum. Appendix~\ref{app:localprofile} supplies the complete argument.

Strict positivity follows from four disjoint Gaussian bridge probes. A product $W$ of their precision-weighted linear functionals is orthogonal to every nuisance term, which involves at most two time slots, but has $\E[Wq_4]\ne0$ because $q_4$ has a genuine four-time kernel. Hence the squared residual is at least $|\E[Wq_4]|^2/\E W^2>0$. The independent probes are not raw OU observations from disjoint intervals. The witness pairing may be negative; only its nonzero magnitude is required. No global profiling, explicit box radius, or evaluated three-nuisance optimum is asserted.

\section{An exact harmonic illustration}\label{sec:coefficient}
At $\alpha=\kappa=T=1$, $N=16$, the exponentially decaying causal kernel yields an infinite-past limit of $\xi_t$. Define
\begin{equation}
J_{\rm memory}=\E(\xi_\infty-\ell(Y_0))^2,\qquad J_{\rm full}=J_{\rm current}+J_{\rm memory}.\label{eq:J}
\end{equation}
The limit is taken \emph{after differentiating at $g=0$}. The exact values are
\begin{align}
J_{\rm current}&=\frac{236}{94585080322265625},\notag\\
J_{\rm memory}&\simeq4.1291182224804646\times10^{-16},\notag\\
J_{\rm full}&\simeq2.908019921706359\times10^{-15}.\label{eq:ratevalues}
\end{align}
Thus $J_{\rm memory}/J_{\rm current}=0.16548855031078194\ldots$, a $16.548855031\ldots\%$ gain relative to the current-only coefficient (Fig.~\ref{fig:rates}). These $J$ values are squared coefficient norms per unit duration in the harmonic reference experiment. The fixed-window Hellinger coefficient uses the additional factor $1/4$ in \eqref{eq:pathhell}; these are not reported as nonlinear KL rates.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{harmonic_coefficients.pdf}
\caption{Exact derivative-first harmonic coefficients at $\alpha=\kappa=T=1$, $N=16$. Memory adds approximately $16.55\%$ relative to the current-only coefficient; the exact value is given in the text. This is not a positive-$g$ nonlinear information rate or the optimum with all three calibration parameters free.}\label{fig:rates}
\end{figure}
The kernel has 222 merged OU-cascade monomials. All 24,753 unordered pair moments were evaluated by stationary recursion and interleaved-cone Wick integration. Appendix~\ref{app:cascade} gives the recipe and exact values. A subsequent internal check independently regenerated every component and Wick integral, still assuming the printed Gaussian formula. This is not external validation, a minimal state dimension, or an exact nonlinear filter.

Volterra/Wiener expansions and cross-correlation methods are established~\cite{Rugh1981,LeeSchetzen1965}. Polynomial-process theory supplies a related computational principle~\cite{CuchieroEtAl2012}, but the weighted cascade closure used here is proved directly rather than identified with ordinary degree preservation. Historical gridded DRE3 quadrature was exploratory and \emph{nonconverged}, including values below an exact projection lower bound. Those grids are not used as numerical validation and have not been retroactively certified by the rational calculation.

\section{The nonlinear long-record boundary}\label{sec:boundary}
Strong convexity gives the long-record sufficiency direction. Since $\nabla^2V\ge\alpha I$, the equilibrium spectral gap is at least $\alpha$, and for a polynomial scalar statistic $f$,
\begin{equation}
\Var_g\left(\frac1t\int_0^t f(Y_s)\dd s\right)\le\frac{2\Var_g(f)}{\alpha t}.\label{eq:timevariance}
\end{equation}
For Rook/Shrikhande, choose $f=F_q$ from \eqref{eq:static}. Its two means differ by order $g^4$ and its variances remain bounded. A calibrated midpoint test is therefore consistent if $tg^8\to\infty$. The threshold requires the exact finite-$g$ means; this is a sufficiency theorem, not a supplied practical calibration procedure. It does not rule out more effective long-record statistics.

The missing necessity result has a precise formulation. Let $\pi_{G,g,t}$ be the model's conditional distribution given the observed path and put
\begin{equation}
\beta_{G,g}=-\alpha Y-g\pi_{G,g}(S_3),\qquad u_{G,g}=-\frac g\sigma\pi_{G,g}(S_3).\label{eq:drifts}
\end{equation}
Both filters are evaluated on the \emph{same} observed path. Finite-horizon equivalence and finite entropy give
\begin{equation}
D(P_{R,g}^t\Vert P_{S,g}^t)=D(p_{R,g}\Vert p_{S,g})+\frac12\E_{R,g}\int_0^t|u_{R,g}-u_{S,g}|^2\dd s.\label{eq:entropy}
\end{equation}
This uses the classical entropy--adapted-drift representation; Lehec~\cite[Section 2.2, Theorem 2]{Lehec2013} presents F\"ollmer's construction. The random initial ratio and the terminal-entropy uniform-integrability step are essential in the present model-to-model identity. Appendix~\ref{app:entropy} verifies them.

The one-time KL and chi-square divergences are $O(g^8)$ in both directions. Same-law filtered cubic-energy estimates and an integrated wrong-model moment bound imply a generic duration estimate $O(g^2(1+t))$. They do \emph{not} prove the desired cancellation
\begin{equation}
\E_{R,g}\int_0^t|u_{R,g}-u_{S,g}|^2\dd s\ \le\ C(1+t)g^8,
\quad t\ge0,\ 0<g\le g_0,\label{eq:open}
\end{equation}
with one constant independent of duration and small $g$. If established, \eqref{eq:open}, the initial entropy bound and Pinsker's inequality would give indistinguishability when $(1+t)g^8\to0$. It remains open.

A bounded harmonic coefficient cannot replace this premise. The deterministic Gaussian drift contrast
\begin{equation}v_g(t)=g^4+\frac{g^5t}{1+g^4t}\label{eq:countercontrol}\end{equation}
has leading fixed-time coefficient $1$, and $|v_g|\le2g$, but at $T_g=g^{-4}$ its integrated squared drift is at least $T_gg^2/18$. Dividing by $(1+T_g)g^8$ diverges. This is a logical countercontrol, not a counterexample to our stationary graph model. It proves that fixed-window expansions plus a generic energy bound cannot justify the exchange of limits.

Existing filter results are useful directions, not automatic solutions. Higher-order filter stability requires kernel and derivative assumptions~\cite{TadicDoucet2020}; global two-sided comparisons fail for translated Gaussian transition densities on an unbounded state space. Continuous-time likelihood analysis requires regularity of the combined state, filter and tangent process~\cite{SuracePfister2018}. Affine-signal contraction with log-concave observation factors~\cite{Whiteley2021} does not directly cover the positive-$g$ cubic signal and endogenous aggregate observation. Observability of initial laws under a fixed model~\cite{vanHandel2008} is also different from unknown-generator identification. No nonlinear LAN, positive-$g$ KL-rate expansion, duration-uniform profiled theorem, or operational finite-$g$ regime is claimed.

\begingroup
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2ex plus -.5ex minus -.2ex}{1ex plus .2ex}{\normalfont\Large\bfseries}}
\makeatother
\section{Verification and reproducibility}\label{sec:verification}
\looseness=-1
Computational checks differ from analytic proofs. Historical controls returned 98 zero differential-operator residuals and checked 64 four-vertex patterns, 600 tree decompositions and selected temporal kernels. Publication preparation first recomputed the stationary recurrence from inherited components. A subsequent internal check regenerated 4,096 raw terms into 222 components and freshly evaluated all 24,753 Wick integrals, with no mismatches. Its writer had read canonical code but imported none. Both checks assume the printed Gaussian formula and likelihood expansion; finite checks do not prove the general stochastic theorems.

\looseness=-1
The bounded Lean development now contains eleven final modules and 43 audited declarations: 29 inherited conditional metric/profile and exact-certificate declarations, plus 14 new finite weighted one-nuisance results. The extension derives an attained unique residual minimizer and a conditional profile limit; it does not instantiate the three-nuisance physical model. No stochastic identification, polynomial-domain analysis, root-density regularity, physical inverse chart, Wick kernel, nonlinear filter estimate or \eqref{eq:open} is formalized. The optional derivative-to-secant probe failed because its scalar mean-value dependency was absent from the cache. Its result is excluded. The formal status remains \emph{partial}, with explicit unverified physical bridges (Appendix~\ref{app:formal}), not a full machine-checked proof of this paper.

\looseness=-1
The accompanying source package records claim-to-source bindings, canonical member hashes, build commands, figure inputs, exact fractions and inspection receipts. The canonical cumulative scientific archive is unchanged. Historical failures and nonconverged arrays remain in that archive but are not needed to build the paper. Third-party primary fulltexts are not redistributed in the manuscript package. Public archival deposition, independent specialist proof review and a clean external formal reproduction remain release gates.

\section{Research method and contributions}\label{sec:contributions}
\looseness=-1
Mark Gladden directed the AbPh research and manuscript workflow at EQP AI. OpenAI models contributed substantively to derivations, proof drafts, exact-check code, literature comparison, criticism, formalization attempts and writing. Internal AI criticism is not external human peer review. The analytic results outside the stated conditional formal scope have not been independently validated by an external mathematical referee.

\section{Discussion}\label{sec:discussion}
\looseness=-1
The same scalar channel admits exact identification and severe statistical degeneracy. The structural theorem requires positive centered quartics and exact-law access. The fixed-window exponent reflects graph-invariant cancellations and root-density regularity; local calibration preserves it only after a singular spring direction is included. The principal unfinished step is \eqref{eq:open}, needed for long-record necessity. Stable observables, finite-$g$ calibration and usable constants are separate requirements for practical recovery. Neither factorial orbit certificates nor exact harmonic coefficients settle them.

\endgroup
\clearpage\onecolumn\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000021&version=1}{original Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1199}{merged Lean Pool PR~\#1199} cover both directions of Theorem~1. The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-11-000014&version=1}{higher Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1289}{merged Lean Pool PR~\#1289} add the fixed-window Theorems~4--6 and four stationary scalar companions to Eq.~(30). The higher results separate the full path coefficient from its static projection and include the local calibrated profile. The duration-uniform nonlinear bound in Eq.~(48) remains open.
\par

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited where their results and methods enter, and the contributors to the computational and formal tools. Citation implies neither participation nor endorsement. The review package contains manuscript sources, reproducibility scripts, evidence bindings and verification limitations. A public versioned scientific archive is not yet deposited; no public availability or external validation is implied.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: appendices.tex
\section{Finite operator extraction and its domains}\label{app:operators}
All calculations use $[F,G]=FG-GF$ on polynomials. Smooth cutoff approximation in every finite $L^q(\mu)$ gives the iterated generator domains needed in \eqref{eq:words}. In detail, for $p_R=\chi(x/R)p(x)$, each term of $\cL p_R-\cL p$ is either a convergent polynomial term or an annular error bounded by a polynomial times a power of $R^{-1}$. The bound $e^{-V/T}\le Ce^{-c|x|^4}$ makes these errors vanish in $L^q$. Closedness of the generator gives $p\in\operatorname{Dom}(\cL_q)$; repeating with $\cL^kp$ gives every finite iterated domain. Strong semigroup continuity and H\"older then justify successive rightmost-gap differentiation. No appeal to arbitrary polynomial pushforward moment determinacy is made.

For the extractor, $b=2TDU$ in the transformed representation. The degree-five part is $3\sum_i g_i^2x_i^5$. Its third collective derivative is $180\sum_i g_i^2x_i^2$. The cubic interaction terms are $\sum_i g_ir_ix_i^3+3\sum_i g_ix_i^2(Kx)_i$; they contribute $6\sum_i g_ir_i$ and $18\sum_i g_ir_i$. Terms containing $h$ have degree at most two. Since $\ad_A^3 M_b=(-2T)^3M_{D^3b}$, \eqref{eq:extractor} follows, including its constant and sign.

The support calculation can be made quantitative. With $a_{\min}=\min_i a_i$, on $q(x)\le\epsilon$,
\begin{equation}
|V(x)-V(0)|/T\le R(\epsilon):=\frac{\norm h\sqrt{\epsilon/a_{\min}}+\norm K\epsilon/(2a_{\min})+g_{\max}\epsilon^2/(4a_{\min}^2)}T.
\end{equation}
The ratio of the small-ball probability to its leading term in \eqref{eq:smallball} lies between $e^{-R(\epsilon)}$ and $e^{R(\epsilon)}$. This proves the dimension exponent without numerical quadrature or an unknown-parameter circularity.

Write $Q_1=E-cI$ and define
\begin{equation}
Q_{k+1}=-\frac1{8T}[[H,E],Q_k]=M_{\sum_i a_i^{k+1}x_i^2}.
\end{equation}
The matrix $(\lambda_\ell^k)_{\ell,k=1}^m$ is invertible because the recovered distinct $\lambda_\ell$ are nonzero. It gives the group quadratics $K_{2,\ell}$. Put $J_\ell=[H,K_{2,\ell}]$, $J=\sum_\ell J_\ell$, and
\begin{equation}
F=\frac{\ad_A^2B}{4T^2}=M_{D^2b},\qquad
W_3=\frac{\ad_J(\ad_J+4T)F}{5760T^2}=M_{\sum_i g_i^2x_i^3}.
\end{equation}
Indeed, $F$ has degrees $0,1,3$, its degree-three part is $60\sum_i g_i^2x_i^3$, and the Euler polynomial removes degrees zero and one. For the group of common strength $g_\ell$,
\begin{equation}
K_{1,\ell}=-\frac{[A,K_{2,\ell}]}{4T},\quad K_{3,\ell}=-\frac{[J_\ell,W_3]}{12Tg_\ell^2},\quad
K_{k+1,\ell}=-\frac{[[H,K_{3,\ell}],K_{k,\ell}]}{6Tk}\quad(k\ge3).
\end{equation}
These are the multipliers by the corresponding group power sums. Together with constants, Newton identities generate the polynomial invariants for $\prod_\ell\mathfrak S_{n_\ell}$.

Finally $H_s$ has Euler degrees $-2$ for the Laplacian and $0,1,2,3,4,6$ for its multiplier terms. For $d=3,4$ let
\begin{equation}
p_d(z)=\prod_{\substack{e\in\{-2,0,1,2,3,4,5,6\}\\e\ne d}}\frac{z+4Te}{4T(e-d)}.
\end{equation}
The superfluous degree-five root is harmless. Then $2Tp_4(\ad_J)H=M_{P_4}$ and $2Tp_3(\ad_J)H=M_{P_3}$. The constant $-2TN$ in $J$ has no commutator effect. After a permutation preserving $g$, equality of $P_4,P_3$ identifies the coefficients $K_{ii}$ from $x_i^4$, $K_{ij}$ from $x_i^3x_j$ for $i\ne j$, and $h_i$ from $x_i^3$. The joint product \eqref{eq:orbit} supplies one such permutation, completing all steps of Theorem~\ref{thm:identification}.

\section{High-order root-density regularity}\label{app:regularity}
Fix $\tau,g_0<\infty$. The initial normalizer $D_G(g)=c_G(g)^{-1}$ is positive on $[0,g_0]$, with each fixed-order derivative bounded by a Gaussian moment. All derivatives of $c_G$ are therefore bounded there. Let $W=1+|a_\tau|+b_\tau$. It has every finite moment under the harmonic full-path law. Bell-polynomial differentiation of \eqref{eq:likelihood} gives, for each fixed $j$,
\begin{equation}
T_j(g):=\frac{R^{(j)}(g)}{R(g)},\qquad |T_j(g)|\le C_jW^j,\qquad
\sup_{0\le g\le g_0}|R^{(j)}(g)|\le BC_jW^j,
\end{equation}
where $B$ is the deterministic bound in \eqref{eq:bound}. This proves strong right $L^p$ differentiability at every finite order and finite $p$.

Choose a regular conditional kernel of the full harmonic path given $Y$. The conditional derivative envelopes are finite outside one common null set (use countably many orders and compact parameter intervals). Differentiate $r(g,y)$ under this \emph{fixed} kernel. For every finite full path, $\inf_{g\in[0,g_0]}R(g)>0$; its conditional expectation is positive almost surely. Consequently $r(g,y)$ has a positive compact-parameter lower bound for almost every $y$, though no bound uniform in $y$. Pointwise square-root differentiation is legitimate, and Bayes' identity gives
\begin{equation}\frac{r^{(j)}(g,y)}{r(g,y)}=\E_{P_{G,g}}[T_j(g,X)\mid Y=y].\label{eq:bayesderiv}\end{equation}
A $k$th root derivative is a sum of terms $\sqrt r\prod_j(r^{(j)}/r)^{m_j}$ with $\sum_jjm_j=k$. Conditional H\"older, followed by integration under $Q$, gives
\begin{equation}
\norm{\partial_g^k\sqrt r}_2^2\le C_k\E_{P_{G,g}}W^{2k}\le C_kB\E_{Q_G}W^{2k}.
\end{equation}
For the continuity step, the pointwise fundamental theorem and Cauchy--Schwarz yield
\begin{equation}
\norm{F_k(g)-F_k(h)}_2^2\le |g-h|\int_h^g\norm{F_{k+1}(s)}_2^2\dd s\le M_{k+1}^2|g-h|^2,
\end{equation}
where $F_k=\partial_g^k\sqrt r$. Joint measurability gives Bochner integrals, and the integral identity for $F_{k-1}$ identifies $F_k$ as the strong derivative. Thus bounded derivative norms have not been mistaken for differentiability. If two densities first differ by $g^rq_r$, the root difference is $g^rq_r/2+o_{L^2}(g^r)$, proving the quarter factor in \eqref{eq:pathhell}.

For joint quadratic-parameter regularity, fix $K_0=\alpha I+\kappa L$ and set
$\Delta K=(a-\alpha)I+(k-\kappa)L$ and $W_{a,k,u}(x)=x^{\mathrm T}\Delta Kx/2+uS_4(x)/4$. The full density relative to the fixed full harmonic law is $c\exp(\mathcal A)$, where
\begin{equation}
\mathcal A=-\frac{W(X_0)+W(X_\tau)}{2T}+\frac12\int_0^\tau\Delta W\dd s
-\frac1{2T}\int_0^\tau\nabla W\cdot K_0X\dd s-\frac1{4T}\int_0^\tau|\nabla W|^2\dd s.
\label{eq:jointaction}
\end{equation}
For $a,k>0$, quartic bulk terms are bounded above by $9NTu/(8a)$ per unit time, sextic terms and quartic endpoints are nonpositive, and the remaining positive quadratic part is at most $C_\tau\norm{\Delta K}(1+\sup_{s\le\tau}|X_s|^2)$. A small exponential-square moment of the Gaussian path supremum, after shrinking the quadratic rectangle, dominates the density and every prescribed finite collection of polynomial derivative multipliers. This also gives stopped uniform integrability.

For the squared modulus of each mixed root derivative, conditional H\"older gives a common integrable pointwise majorant of the form $\E_{Q_G}[H_m(X)\mid Y]$. Dominated convergence, then the Bochner fundamental theorem on parameter segments, proves joint $C^m$ into $L^2(Q)$ on a small closed half-neighborhood $u\ge0$. The neighborhood may depend on $m$ and $\tau$. For the inverse-function argument one uses $m=5$ and the artificial extension, for $u<0$,
\begin{equation}
f_{\rm ext}(a,k,u)=\sum_{j=1}^6e_jf(a,k,-ju),\quad(e_1,\ldots,e_6)=(21,-70,105,-84,35,-6).
\label{eq:reflection}
\end{equation}
The identities $\sum_je_j(-j)^r=1$ for $0\le r\le5$ match all derivatives. This extends a Hilbert-valued map only: negative quartic probability models are never introduced.

\section{Spatial accounting and the tree decomposition}\label{app:treewidth}
Each quartic action vertex contributes one time and one site center, including an $X^3KX$ vertex. A sextic vertex costs two powers of $g$ and still has one center. Normalization derivatives obey the same weighted accounting. Exact interpolation on the finite union of adjacency spectra yields common coefficients for the two graphs and is bounded on the compact time box. Thus no infinite spectral series is exchanged with the time integrals.

For each matrix entry $A^\ell_{uv}$, introduce a separate walk with $\ell-1$ internal vertices. These are homomorphisms, not injective embeddings: different pattern vertices may map to the same graph vertex. First apply every identity-matrix factor by identifying only the original centers. Delete an all-ones restriction but retain its isolated centers in the pattern count. Direct adjacency loops vanish for simple target graphs, and repeated direct edges collapse because $A_{ij}^2=A_{ij}$. Subdivided loops and parallel paths remain.

Put the $v$ remaining centers in a central bag. For a path $u,x_1,\ldots,x_k,v$, attach bags
$\{u,v,x_k\},\{u,x_k,x_{k-1}\},\ldots,\{u,x_2,x_1\}$ in that order to the central bag. Direct edges are already covered there. The same construction with $u=v$ handles a subdivided loop. Every edge is covered, and the bags containing each vertex are connected. Separate paths attach separately. This proves width at most $\max(v-1,2)$, including disconnected diagrams. A three-edge subdivided loop shows why the floor two cannot simply be removed.

For the Rook/Shrikhande specialization, equal strongly regular parameters determine every homomorphism count of a simple pattern on at most four vertices other than $K_4$. Indeed such a pattern has a vertex of degree at most two. Summing over its image gives a factor $N$ for degree zero, $d$ for degree one, or the common-neighbor expression
\begin{equation}
(A^2)_{ij}=\mu+(\lambda-\mu)A_{ij}+(d-\mu)\delta_{ij}
\end{equation}
for degree two. Deletion or contraction reduces to a smaller pattern, with adjacency loops zero. Here $N=16,d=6,\lambda=\mu=2$. The Rook graph has exactly eight four-cliques, its rows and columns. The Shrikhande graph has none because every vertex neighborhood is a six-cycle and has no triangle. Thus $\homc(K_4,R)-\homc(K_4,S)=8\cdot4!=192$. This algebraic reduction, not the finite enumeration alone, establishes the needed count cancellation.

\section{The full fourth coefficient and a static derivation}\label{app:score}
Let $\Delta$ mean Rook minus Shrikhande. The order-four unnormalized conditional coefficient is $\E[a^4/24-a^2b/2+b^2/2\mid Y]$. The last two terms have at most three centers and cancel. A quadratic $a$ vertex cannot support $K_4$, which requires at least three contracted legs at every center, and therefore also cancels. Put
\begin{equation}
A_4=\frac{S_4(X_0)+S_4(X_\tau)}{8T}+\frac1{2T}\int_0^\tau\sum_iX_i^3(KX)_i\dd s,\qquad
D_4=\frac{\E_{\mu_0}S_4^4}{(4T)^4\,4!}.
\end{equation}
Equal lower normalizer coefficients give
\begin{equation}q_{4,\tau}=\frac1{24}\Delta\E[A_4^4\mid Y]-\Delta D_4.\label{eq:qfour}\end{equation}
This retains the stationary normalizer, endpoints and lower-chaos contractions.

For a fully finite prescription define $\lambda_+=\alpha+4\kappa$, $\lambda_-=\alpha+8\kappa$, and, for $a,b\in\{0,1\}$,
\begin{align}
f_\pm^{ab}(r)&=T\lambda_\pm^{a+b-1}e^{-\lambda_\pm r},&
b_{ab}(r)&=(f_+^{ab}(r)-f_-^{ab}(r))/4,\\
c_{ab}(r)&=(f_-^{ab}(r)-2f_+^{ab}(r))/16,&
u_{ab}(r)&=(f_+^{ab}(r)+f_-^{ab}(r))/2.
\end{align}
The dark covariance is $u_{ab}I+b_{ab}A+c_{ab}J$. Its identity terms identify centers and so cancel in the four-center graph difference. At four time labels introduce $z_{i0}=u_i,z_{i1}=v_i$ and
\begin{equation}
B_{ij}=\sum_{a,b=0}^1b_{ab}(|t_i-t_j|)z_{ia}z_{jb},\qquad
C_{ij}=\sum_{a,b=0}^1c_{ab}(|t_i-t_j|)z_{ia}z_{jb}.
\end{equation}
For $e_i=0$ use $\partial_{u_i}^4$; for $e_i=1$ use $\partial_{u_i}^3\partial_{v_i}$. Let $\mathcal D_e$ be their product, and set
\begin{equation}
\mathcal Q_e(t;m)=192\left.\mathcal D_e\left[
 e^{\sum_i m_i(u_i+\alpha v_i)}\prod_{i<j}\{e^{C_{ij}+B_{ij}}-e^{C_{ij}}\}\right]\right|_{z=0}.
\label{eq:Qkernel}
\end{equation}
With $\nu_0=(\delta_0+\delta_\tau)/(8T)$ and $\nu_1=\dd t/(2T)$, the complete formula is
\begin{equation}
q_{4,\tau}(y)=\frac1{24}\sum_{e\in\{0,1\}^4}\int\mathcal Q_e\left(t;\frac{y(t_1)}{16},\ldots,\frac{y(t_4)}{16}\right)\prod_i\nu_{e_i}(\dd t_i)-\Delta D_4.
\label{eq:fullkernel}
\end{equation}
At $\tau=0$ the two atoms combine to $\delta_0/(4T)$, as they must. The product in \eqref{eq:Qkernel} needs only ten matching extensions: $K_4$ itself, one doubled edge (six choices), or two disjoint doubled edges (three choices). A doubled edge replaces $B$ by $CB+B^2/2$. All larger multiplicities exceed the quartic capacity at a vertex. Every coefficient is therefore obtained by finite polynomial differentiation, not by summing an infinite perturbation series.

For a transparent static calculation, at one time put
\begin{equation}
b=\frac{T\kappa}{(\alpha+4\kappa)(\alpha+8\kappa)},\qquad
c=\frac T{16}\left(\frac1{\alpha+8\kappa}-\frac2{\alpha+4\kappa}\right),\quad d=bc+\frac12b^2.
\end{equation}
The ten extensions yield the unnormalized graph difference
\begin{equation}
\frac{192(4!)^4}{24(4T)^4}\bigl[b^6m^4+6b^5dm^2+3b^4d^2\bigr],\qquad m=y/16.
\label{eq:staticalgebra}
\end{equation}
Subtract its harmonic expectation to apply the normalizer. Write $m=\sqrt{T/(16\alpha)}Z$ and use $Z^2=H_2+1$, $Z^4=H_4+6H_2+3$. Simplification gives \eqref{eq:staticcoeff}. At unit parameters, orthogonality $\E H_2^2=2$, $\E H_4^2=24$ gives
\begin{equation}
\norm{q_{4,0}}_2^2=2\left(\frac8{307546875}\right)^2+24\left(\frac1{205031250}\right)^2=\frac{182}{94585080322265625},
\end{equation}
and its quarter is \eqref{eq:statichell}. The matching structure also shows that \eqref{eq:fullkernel} is even and of total observation degree at most four. Centering removes its zeroth chaos, so it lies in the second and fourth Gaussian chaoses, without implying any finite-dimensional nonlinear sufficient statistic.

\section{Separating memory and the singular nuisance}\label{app:witness}
The first log coefficient, with $m=y/N$ and dark diagonal variance $v$, is
\begin{equation}
\begin{split}
L_1(y)={}&\frac{3v}{2\alpha}+\frac{3T}{4N\alpha^2}
-\sum_{r\in\{0,\tau\}}\left[\frac{y_r^4}{8TN^3}+\frac{3vy_r^2}{4TN}\right]\\
&+\int_0^\tau\left[-\frac{\alpha y_s^4}{2TN^3}+\left(\frac3{2N^2}-\frac{3\alpha v}{2TN}\right)y_s^2+\frac{3v}2\right]\dd s.
\end{split}\label{eq:L1}
\end{equation}
The full harmonic trap score is
\begin{equation}
S_\alpha=\frac1{2\alpha}-\frac{y_0^2+y_\tau^2}{4NT}+\frac\tau2-\frac\alpha{2NT}\int_0^\tau y_s^2\dd s.
\end{equation}
This proves $\partial_kL_1=3v_kS_\alpha$ as a path identity, not merely a static identity. The entire second log coefficient is
\begin{equation}
L_2=-\E[b\mid Y]+\tfrac12\Var(a\mid Y)-\tfrac12\Var_{\mu_0}[S_4/(4T)].\label{eq:L2}
\end{equation}
It includes endpoint, sextic and normalization terms. In the bulk quartic action, write $X=m\one+z$ and
\begin{equation}
\sum_iX_i^3(KX)_i=N\alpha m^4+3m^2z^{\mathrm T}(K+\alpha I)z+mR(z)+U(z).
\end{equation}
The $m^3$ term vanishes. Wick contraction of the quadratic dark term gives \eqref{eq:twotime}. Explicitly,
\begin{equation}
\partial_kF(r)=\sum_\lambda m_\lambda\lambda_k e^{-2\lambda r}
\left[-\frac{2\alpha(\lambda+\alpha)}{\lambda^3}-\frac{2r(\lambda+\alpha)^2}{\lambda^2}\right]<0,
\end{equation}
with $\lambda_k=4,8$. For nonzero bumps $h_1,h_2$ in disjoint interior intervals, $D_{h_1}^2D_{h_2}^2$ kills all one-time terms and all two-time terms of total degree at most two. Its value on $\mathcal K$ is
\begin{equation}
\frac{18}{N^4}\int_{I_1\times I_2}h_1(s)^2h_2(t)^2\partial_kF(|s-t|)\dd s\dd t<0.
\end{equation}
Thus the nuisance span has dimension three.

More generally, a polynomial path functional with at most $m$ time slots is killed by $m+1$ directional derivatives in disjoint interior supports: two derivatives must hit the same slot, where the two bump functions have zero product. Finite log coefficients of order $n$ have at most $n$ slots, and parameter differentiation adds no slots. Hence $S_\alpha,S_g$ have one slot and $\mathcal K$ at most two.

In contrast, the all-bulk quartic part of $q_4$ has four slots. At unit parameters, in $Z=Y/4$ coordinates, it is
\begin{equation}
\frac{81}{32}\int_{[0,\tau]^4}\mathcal K_4(t_0,t_1,t_2,t_3)\prod_{i=0}^3Z_{t_i}\dd\mathbf t,
\end{equation}
where
\begin{equation}
\mathcal K_4(\mathbf t)=\sum_{c\in\{+,-\}^6}\left[\prod_{i<j}\frac{\operatorname{sgn}(c_{ij})}{4\lambda_{c_{ij}}}\right]
\prod_i(1+D_i)\exp\left[-\sum_{i<j}\lambda_{c_{ij}}|t_i-t_j|\right],
\quad D_i=\sum_{j\ne i}\lambda_{c_{ij}},\quad(\lambda_+,\lambda_-)=(5,9).
\label{eq:fourkernel}
\end{equation}
On an ordered cone this is real analytic. Along four equally spaced times with increasingly large separation, the all-plus term is uniquely slowest and has nonzero coefficient. Therefore the kernel is not identically zero on the cone, and cannot vanish throughout the ordered simplex of any positive window. This reasoning extends to positive $\alpha,\kappa,T$ with the corresponding rates and factors. Four small separated bump supports around a nonzero point make the mixed fourth derivative nonzero. Endpoint terms and terms of observation degree at most two do not survive this derivative.

For the normalized unit OU law, take smooth bumps with $h_i,h_i'$ zero at support boundaries and define
\begin{equation}
U_i=\frac1{\sqrt2}\int(h_i'+h_i)\dd B=\frac12\int(h_i-h_i'')Z_s\dd s,\qquad
n_i=\E U_i^2=\frac12\int[(h_i')^2+h_i^2]\dd s.
\end{equation}
Their disjoint supports make their Cameron--Martin inner products zero; they are independent Gaussian \emph{precision-weighted probes}. For $W=\prod_{i=1}^4U_i$, repeated Gaussian integration by parts gives
\begin{equation}
\E[WF]=\E[D_{h_1}D_{h_2}D_{h_3}D_{h_4}F],\qquad \E W^2=\prod_i n_i.
\end{equation}
Cylinder approximation and finite Gaussian polynomial moments justify this for the compact-kernel functionals above. Consequently $W$ annihilates the nuisance span but detects $q_4$, proving strict residual positivity. For general physical units use the Cameron--Martin inner product $(1/\sigma^2)\int(h_i'+\alpha h_i)(h_j'+\alpha h_j)\dd s$; the same argument applies. Gaussian quasi-invariance also justifies the directional argument for almost-sure equalities: first take countably many rational translations, then use polynomial continuity.

The inherited exact example uses adjacent intervals of width $\delta=1/16$ and $h_i(t)=(t-i\delta)^2((i+1)\delta-t)^2$ on the $i$th interval. Its common variance is $n(\delta)=\delta^7/105+\delta^9/1260$. At $\tau=1/4$ the certified pairing is approximately $-3.35595634865586\times10^{-36}$ and the resulting Hellinger-coefficient lower bound is approximately $1.77469583583629\times10^{-30}$. Exact rational enclosures, not sampled quadrature, exclude zero. This very small witness bound is not the optimum or evidence of an accessible experiment. Its sign changes with interval width, so a universally positive pairing is not asserted.

The strict-memory argument for \eqref{eq:memory} is analogous: three disjoint historical bump derivatives detect the all-bulk cubic kernel of $\xi_t$ while annihilating a function of the endpoint alone. Every current-to-history edge contributes exponential decay at least $\alpha+4\kappa$. Minkowski's inequality gives an integrable envelope $Ce^{-(\alpha+4\kappa)(a_1+a_2+a_3)}$ for the historical ages. The same three-bump argument detects the nonzero infinite-past cubic kernel, so its memory residual has $J_{\rm memory}>0$; this does not follow from finite-time positivity alone. Old endpoint terms and omitted tails vanish exponentially, so $\E\eta_t^2\to J_{\rm memory}$ and $\int_0^t\E\eta_s^2\dd s=tJ_{\rm memory}+O(1)$. This still differentiates before taking long time.

\section{Localization before taking the profile infimum}\label{app:localprofile}
We give the fixed-box argument because a pointwise expansion along prescribed smooth paths would not prove Theorem~\ref{thm:profile}. Let $\cH=L^2(Q_\alpha^\tau)$ and $f_G(a,k,u)=\sqrt{\dd P_{G,a,k,u}^\tau/\dd Q_\alpha^\tau}$. Appendix~\ref{app:regularity} gives joint $C^5$ and the artificial extension \eqref{eq:reflection}. At $u=0$ the observed law is independent of $k$, and
\begin{equation}
f_G(\alpha,k,0)=1,\quad \partial_af_G=S_\alpha/2,\quad
\partial_uf_G(\alpha,k,0)=\{S_g+3[v(\alpha,k)-v(\alpha,\kappa)]S_\alpha\}/2.
\end{equation}
The static $H_2,H_4$ components make $S_\alpha,S_g$ independent. Write $V=\spanof\{S_\alpha,S_g\}$, with orthogonal projection $\Pi$, and define
$\mathcal R(f)=(\ip f{S_\alpha},\ip f{S_g})$. Its derivative in $(a,u)$ at the baseline is half the positive definite Gram matrix. The parameterized inverse-function theorem provides a common small chart, with uniformly bounded inverse derivative, such that
\begin{equation}
\mathcal R f_S(a_*(g,k),k,u_*(g,k))=\mathcal R f_R(\alpha,\kappa,g).
\label{eq:chart}
\end{equation}
Shrinking a convex rectangle makes the Jacobian uniformly close to its invertible baseline value, giving uniform inverse Lipschitz control there. Put $F(g,k)=f_S(a_*(g,k),k,u_*(g,k))$. Differentiation at zero gives
\begin{equation}
a_*(0,k)=\alpha,\quad u_*(0,k)=0,\quad
\partial_ga_*(0,k)=-3[v(\alpha,k)-v(\alpha,\kappa)],\quad \partial_gu_*(0,k)=1.
\end{equation}
Hence $u_*>0$ uniformly for small positive $g$; the constructed profile remains physical. The zeroth and first $g$ jets of $F$ are independent of $k$. Equal graph jets through order three at $k=\kappa$ give
\begin{equation}
a_*(g,\kappa)-\alpha=O(g^4),\quad u_*(g,\kappa)-g=O(g^4),\quad
F(g,\kappa)-f_R(\alpha,\kappa,g)=O_\cH(g^4).
\end{equation}
Only the zeroth and first jets, not the second jet, are claimed independent of $k$.

Let $n=\mathcal K-\Pi\mathcal K\ne0$. Taylor's integral formula factors the reduced spring derivative as
\begin{equation}
\partial_kF(g,k)=g^2D(g,k),\qquad
D(g,k)=\int_0^1(1-s)\partial_g^2\partial_kF(sg,k)\dd s.
\end{equation}
The coefficient at the baseline is $D(0,\kappa)=n/2$. To check it, write the common-reference root density as $\exp\{[J(a)+uL_1(a,k)+u^2L_2(a,k)+\cdots]/2\}$. The unprojected coefficient of $g^2$ in $\partial_kF$ is
\begin{equation}
\frac12\partial_kL_2+\frac14L_1\partial_kL_1
-3v_k\left(\frac12\partial_aL_1+\frac14S_\alpha L_1\right)=\frac12\mathcal K.
\end{equation}
The product terms cancel by \eqref{eq:singularscore}; inverse-coordinate corrections lie in $V$. Since $\mathcal R\partial_kF=0$, they subtract $\Pi\mathcal K/2$.

Continuity now gives a fixed $k$ interval and $c>0$ with
\begin{equation}
\ip{\partial_kF(g,k)}n\ge cg^2,\qquad
\bigl|\ip{F(g,k)-F(g,\kappa)}n\bigr|\ge cg^2|k-\kappa|.
\label{eq:secant}
\end{equation}
Suppose an arbitrary sequence $(a,k,u)$ in the small box has Hellinger distance $O(g^4)$. Applying $\mathcal R$ and the inverse Lipschitz bound at the same $k$ shows
$|a-a_*|+|u-u_*|=O(g^4)$ and $\norm{f_S-F(g,k)}=O(g^4)$. Combine this with the baseline bound and \eqref{eq:secant} to obtain $k-\kappa=O(g^2)$. Differentiating the chart gives
\begin{equation}
\partial_ka_*(g,k)=-3v_kg+O(g^2+g|k-\kappa|),\qquad \partial_ku_*(g,k)=O(g^2).
\end{equation}
Integration from $\kappa$ proves the other two rates in \eqref{eq:localization}. Thus
\begin{equation}
C_g=\frac{k-\kappa}{g^2},\quad B_g=\frac{u-g}{g^4},\quad
A_g=\frac{a-\alpha+3v_kg(k-\kappa)}{g^4}
\end{equation}
are bounded for every competitive sequence. No smoothness, convergence or fractional-power exclusion was imposed.

The joint $C^5$ Taylor formula now gives, uniformly for bounded $A,B,C$ in \eqref{eq:gradedpath},
\begin{equation}
f_R(\alpha,\kappa,g)-f_S(a,k,u)=\frac{g^4}2(q_4-AS_\alpha-BS_g-C\mathcal K)+o_\cH(g^4).
\label{eq:profileexpansion}
\end{equation}
The nuisance span is finite-dimensional with positive definite Gram matrix, so its residual has an attained minimum. Fixed minimizing coefficients in \eqref{eq:profileexpansion} give the limsup. For the liminf, the unshifted alternative is already $O(g^8)$ in squared distance. Approximate minimizers with additive $o(g^8)$ error are therefore competitive; localization bounds their rescaled coefficients, and the uniform expansion gives the lower bound by the same minimum. The four-probe witness makes it strictly positive. This proves the infimum/limit statement, including arbitrary sequences inside the fixed box.

For clarity, the harmonic-reference change used in this argument is
\begin{equation}
J(a)=\frac12\log(a/\alpha)-\frac{(a-\alpha)(y_0^2+y_\tau^2)}{2\sigma^2}
+\frac{(a-\alpha)\tau}2-\frac{a^2-\alpha^2}{2\sigma^2}\int_0^\tau y_s^2\dd s.
\end{equation}
Its derivative is $S_\alpha$, and $k$ does not enter. Holding $Z=y\sqrt{\alpha/(NT)}$ fixed while changing $\alpha$ would change the physical path and give the wrong derivatives.

\section{Exact OU cascade integration}\label{app:cascade}
In \eqref{eq:fullkernel}, four choices of current endpoint vertex, mass $1/(8T)$, mean derivative $1/N$ and factor $1/24$ give $\sigma/(48TN)$ before the Gaussian vertex factor. Only the current atom contributes to the Brownian differential; the initial atom stays fixed even at zero duration. Differentiation removes the current mean slot, leaving simple $K_4$ or one of three doubled historical edges.

At unit parameters let $f_+(r)=e^{-5r}/5$ and $f_-(r)=e^{-9r}/9$. Put $B=(f_+-f_-)/4$ and $C=(f_--2f_+)/16$. Doubled edges have
\begin{equation*}
CB+B^2/2=(f_-^2-f_+f_-)/64=-e^{-14r}/2880+e^{-18r}/5184.
\end{equation*}
For the infinite-past limit $h=\xi_\infty/\sqrt{32}$, old initial-endpoint terms vanish by exponential decay. The simple-clique and doubled-edge prefactors are $81/32$ and $81/2$. Expand the three historical vertices into current-atom/bulk choices and order the bulk ages. An atom contributes its current $Z$ power; a bulk vertex contributes its mean power plus its incident edge rates. At each ordered cut, sum the rates of edges crossing it. These positive cut rates and remaining mean powers define the cascade words below. Exact collection of 4,096 raw terms gives 222 components.
At unit parameters write $h=\xi_\infty/\sqrt{32}$. For a finite word $w=((r_1,p_1),\ldots,(r_k,p_k))$, with $r_j>0$ and $p_j\in\{0,1\}$, define
\begin{equation}
J_\varnothing(t)=1,\qquad J_{(r,p),v}(t)=\int_0^\infty e^{-ra}Z_{t-a}^{p}J_v(t-a)\dd a.
\end{equation}
Positive exponential decay and Gaussian moments give existence in every finite $L^p$. Ordered historical times in the causal kernel supply positive cut rates $r_j$ and observation powers $p_j$; endpoint atoms supply external powers. Merging the exact terms gives $h=\sum_{i=1}^{222}c_iZ^{m_i}J_{w_i}$. This is a finite representation of one perturbative coefficient, not an exact positive-$g$ filter.

The cascade differential equation is $\dd J_{(r,p),v}=(-rJ_{(r,p),v}+Z^pJ_v)\dd t$. For
$M(m;w_1,\ldots,w_\ell)=\E[Z^m\prod_jJ_{w_j}]$, stationary It\^o calculus gives
\begin{equation}
\left(m+\sum_jr_j\right)M(m;w_1,\ldots,w_\ell)
=m(m-1)M(m-2;w_1,\ldots,w_\ell)
+\sum_jM(m+p_j;w_1,\ldots,\operatorname{tail}(w_j),\ldots,w_\ell).
\label{eq:recursion}
\end{equation}
Remove empty words; with no words, use the standard Gaussian moment. The recursion terminates by total word length first, then $m$, and every nonterminal denominator is positive. Localization and finite stationary moments justify the expected generator identity. This is the required weighted closure; ordinary total polynomial degree need not be preserved.

Wick integration interleaves the words' age orders, enumerates Gaussian pairings and integrates positive-rate exponential gaps. All 24,753 pairs and signed contributions agree with \eqref{eq:recursion}. Originally both routes used inherited components. The later internal check regenerates them, then recomputes every Wick integral without the recurrence. Both implementations and certificates are supplied. This reduces shared-code risks, but retains the common Gaussian-formula and analytic-likelihood premise.

With
\begin{equation}D=4860496623080643549349450726860196231968325632000000000000000,
\end{equation}
the exact results are
\begin{equation}
\begin{aligned}
J_{\rm memory}&=\frac{2006956517666704767041479647725953656726960563}{D},\\
J_{\rm full}&=\frac{14134421009304994374486434996547915029063088563}{D}.
\end{aligned}
\end{equation}
The exact current projection is
\begin{equation}
\E[h\mid Z_0]=\frac{a_2}4H_1(Z_0)+\frac{a_4}2H_3(Z_0),\qquad
32\norm{\E[h\mid Z_0]}_2^2=\frac{236}{94585080322265625}.
\end{equation}
These fractions yield Fig.~\ref{fig:rates}. No nonconverged gridded value contributes to it. The remaining three-nuisance optimum would additionally require the covariance with the singular spring memory residual and that residual's norm; these quantities have not been evaluated here.

\section{Initial entropy and finite-horizon drift identities}\label{app:entropy}
\subsection{The shared tail prevents a denominator error}
Conditional on $Y=y$ under the harmonic law, write $X=m\one+Z$, $m=y/N$, with dark covariance $C_G=TK_G^{-1}-TJ/(N\alpha)$. Then
\begin{equation}
\frac1{4T}\sum_i(m+z_i)^4=a(y)+U_y(z),\quad a(y)=\frac{y^4}{4TN^3},\quad
4TU_y=\sum_i z_i^2[(z_i+2m)^2+2m^2]\ge0.
\end{equation}
The linear term cancels because $\sum_i z_i=0$. Hence $p_{G,g}(y)=\phi(y)e^{-ga(y)}H_G(g,y)$, where
$H_G=\E e^{-gU_y}/D_G(g)$. Gaussian polynomial moments bound $\partial_g^4H_G$ by $C(1+|y|^8)$ on $[0,g_0]$. Equal lower density jets imply equal lower $H_G$ jets, so $|H_R-H_S|\le Cg^4(1+|y|^8)$.

Since $\E U_y=A_Gy^2+B_G$, Jensen gives $H_G\ge e^{-g(A_Gy^2+B_G)}$, with
$A_G=3\tr C_G/(2TN^2)$ and $B_G=3\sum_i(C_G)_{ii}^2/(4T)$. If $A=\max A_G$ and $B=\max B_G$, then
\begin{equation}
a(y)-Ay^2+TN^3A^2=\frac{(y^2-2TN^3A)^2}{4TN^3}\ge0.
\end{equation}
Therefore
\begin{equation}
\chi^2(p_{R,g}\Vert p_{S,g})=\int\phi e^{-ga}\frac{(H_R-H_S)^2}{H_S}\dd y
\le Cg^8e^{g_0(B+TN^3A^2)}\int\phi(1+|y|^{16})\dd y.
\end{equation}
The reverse direction is identical, and KL is bounded by chi-square. Retaining the common factor $e^{-ga}$ is essential; polynomial derivative bounds alone do not control the denominator. No Hellinger-to-KL upper-bound inference is used.

\subsection{What the nonlinear energy estimate actually controls}
For a fixed symmetric $K\ge\alpha I$, let $s=|x|^2$ and
\begin{equation}
\psi_g(s)=\frac{g^2s^3}{1+gs},\qquad V_g(x)=e^{\eta\psi_g(s)},\qquad 0<\eta\le\frac1{18TN}.
\end{equation}
Direct chain-rule differentiation gives, with $c_0=\min(\alpha,1/N)$, $A=6T(N+4)$ and $C_0=4A^3/(27c_0^2)$,
\begin{equation}
\cL V_g+cg^2|x|^6V_g\le Cg^2V_g,\qquad c=\eta c_0,\quad C=\eta C_0.
\label{eq:lyap}
\end{equation}
For completeness, $\psi'=g^2s^2(3+2gs)/(1+gs)^2$, $0\le\psi''\le6g^2s/(1+gs)$, and
$\cL s\le2TN-2\alpha s-2gs^2/N$. The squared-gradient term in $\cL V/V$ is absorbed by half the negative drift using $18TN\eta\le1$. The remaining maximum follows from
$C_0-As^2+c_0s^3=(3c_0s-2A)^2(3c_0s+A)/(27c_0^2)\ge0$.
Because $\psi_g\le gs^2$ and $S_4\ge s^2/N$, every fixed polynomial multiple of $V_g^2$ is integrable uniformly under the stationary Gibbs laws for $g\in[0,g_0]$. Cutoffs justify It\^o's formula, and $\E V_g(X_0)\le1+C_{\rm init}g^2$.

For the observation filtration let $Z_t=\pi_t(V_g)$, $b_t=\pi_t(\cL V_g)$ and $q_t=\pi_t(|X|^6)$. Conditional Fubini and the full-state martingale imply that $Z_t-Z_0-\int_0^tb_s\dd s$ is a genuine observation-filtration martingale. Conditional covariance of the two increasing functions $s^3$ and $e^{\eta\psi_g(s)}$ is nonnegative, so $\pi_t(|X|^6V_g)\ge q_tZ_t$. Conditioning \eqref{eq:lyap}, multiplying by $\exp[cg^2\int q-Cg^2t]$, and localizing gives a positive supermartingale. Fatou and $Z_t\ge1$ imply
\begin{equation}
\E_{G,g}\exp\left[cg^2\int_0^t\pi_{G,g,s}(|X|^6)\dd s\right]
\le(1+C_{\rm init}g^2)e^{Cg^2t}.
\label{eq:filterenergy}
\end{equation}
This is a same-law projection bound for the genuine nonlinear filter. It is neither filter contraction nor control of parameter derivatives.

\subsection{Finite entropy before the observed identity}
Since $R,S$ have the same harmonic spectrum, choose orthogonal $O$ fixing $\one$ and mapping $K_S$ to $K_R$. After rotating $S$, both full-state models have one harmonic reference and one observation map. Their quartic forms are $W_R=\sum x_i^4/4$ and $W_S=\sum(O^{\mathrm T}x)_i^4/4$. They satisfy $|\nabla W_G|\le|x|^3$ and $|x|^4/(4N)\le W_G\le|x|^4/4$.

Interpolating the positive quartic forms gives $D(\mu_{R,g}\Vert\mu_{S,g})\le C_ag^2$: the second derivative of the interpolating log normalizer is $(g/T)^2\Var(W_S-W_R)$, uniformly bounded by a Gaussian eighth moment. The existing full-path likelihood equivalence and the square-integrable log-ratio stochastic term then give
\begin{equation}
D(P_{R,g}^{\mathrm{full},t}\Vert P_{S,g}^{\mathrm{full},t})
=D(\mu_{R,g}\Vert\mu_{S,g})+\frac{g^2}{4T}\E_{R,g}\int_0^t|\nabla W_R-\nabla W_S|^2\dd s
\le g^2(C_a+C_bt).
\end{equation}
Stationarity controls the sixth moment. Data processing establishes finite observed entropy without assuming \eqref{eq:entropy} circularly.

Under each model, the innovation $(Y_t-Y_0-\int\beta_{G,g})/\sigma$ is Brownian in the observation filtration by projection and L\'evy's characterization. Predictable representation under the harmonic law includes the random initial $Y_0$ and transfers through finite-horizon equivalence. For the R-over-S density martingale $L_t$, therefore,
\begin{equation}
L_0=p_{R,g}(Y_0)/p_{S,g}(Y_0),\qquad \dd L_t=L_t(u_{R,g}-u_{S,g})\dd B_S(t).
\end{equation}
Stop when $L$ exits $[1/n,n]$ or its drift energy exceeds $n$. It\^o's formula for $L\log L$ gives the stopped entropy identity. To pass to the terminal time, use conditional Jensen:
$(L_{\tau_n}\log L_{\tau_n})_+\le\E_S[(L_t\log L_t)_+\mid\mathcal F_{\tau_n}]$.
Conditional expectations of this one integrable terminal variable are uniformly integrable, and the negative parts are bounded by $1/e$. Monotone convergence handles the nonnegative compensators. Changing measure inside the compensator proves \eqref{eq:entropy}, including its initial term and factor $1/2$ for \emph{normalized} drifts.

Finally the variational entropy inequality transfers \eqref{eq:filterenergy} for the S filter onto true R observations. Combining its logarithm with the full-state entropy bound and dividing by $cg^2$ yields
\begin{equation}\E_{R,g}\int_0^t\pi_{S,g,s}(|X|^6)\dd s\le C(1+t).
\end{equation}
At $g=0$ use the common harmonic observation law directly. Jensen's inequality for each cubic drift then gives only the generic $g^2(1+t)$ mismatch bound. Dividing a bound for a $\theta$-filter on $g$-data by $\theta^2$ need not be uniform as $\theta\downarrow0$; the diagonal estimate $\theta=g$ does not justify the parameter differentiation needed for \eqref{eq:open}.

\section{Formal scope and evidence boundaries}\label{app:formal}
The fresh bounded Lean package contains eleven final modules and 43 audited theorem declarations: 29 inherited declarations plus 14 new finite weighted one-nuisance statements. The inherited modules establish conditional metric localization/profile composition and exact reflection and graph certificates. The new finite statements use nonnegative weights $p_i$, a score $s_i$ with $I_{ss}=\sum_i p_is_i^2>0$, and a target $q_i$. They derive
\begin{equation}
\sum_i p_i(q_i-as_i)^2=I_{qq}-\frac{I_{qs}^2}{I_{ss}}+I_{ss}\left(a-\frac{I_{qs}}{I_{ss}}\right)^2,
\end{equation}
thus an attained unique minimizer, the efficient residual, the quarter-factor root-score infimum, and conditional profile convergence under the existing approximation and recovery hypotheses. The weights need not sum to one. No likelihood or probability experiment is constructed by these deterministic finite statements. A positive-information example with absorbed target score also verifies that $I_{ss}>0$ alone does not imply positive efficient residual.

The audit reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, with no \texttt{sorryAx}, custom axioms or native-decision shortcut. False controls were rejected. The derivative-to-secant probe remains excluded: its scalar mean-value dependency was absent, and no broad dependency rebuild was attempted.

Unformalized bridges include Theorem~\ref{thm:profile}'s three-nuisance Hilbert projection, physical $C^5$ root-density map, inverse chart, jets, uniform expansion, recovery sequence and bridge-probe witness; also \eqref{eq:secant}, stochastic identification, filtering, entropy and duration-uniform physical claims. This is partial formal verification, not complete formalization of the main theorems.

The evidence ledger binds claims to canonical derivations and separates current checks from historical receipts. Figures use exact fractions or conceptual relationships, never the nonconverged DRE3 grids. Arrays, failures and reports remain in the unchanged private archive. Public deposition and clean external reproduction remain release requirements.